\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\pa}[2]{\tfrac12\{#1,#2\}}
\calclayout
\title[Seven planes in complex five-space]{Seven planes in complex five-space\\and the containment of equi-isoclinic subspaces}
\author{Abhinav Nigam}
\hypersetup{pdftitle={Seven planes in complex five-space and the containment of equi-isoclinic subspaces},pdfauthor={Abhinav Nigam}}
\date{}
\begin{document}
\begin{abstract}
When can a family of equi-isoclinic $r$-planes use one dimension
more than the span of a pair? For $r\ge2$ we classify existence
and containment in $\C^{2r+1}$ at every nontrivial angle. Families
of six or more are contained in a hyperplane except for six or
seven two-planes in $\C^5$ at squared projection length $1/3$.
We construct the seven from two tetrahedra, answering negatively
the direct complex analogue of a real containment theorem of
Iverson and O. The seven are unique up to unitary equivalence
and permutation. Any five at this angle in the same dimension
and rank determine a unique copy of a forty-plane system indexed
by the points of a finite symplectic space. The seven projectivized orthogonal
complements determine the Burkhardt quartic. We prove local linear stability and
identify when the angle can vary. The key reduction uses the
common perpendicular lines of pairs, whose span has dimension
at most five regardless of rank.
\end{abstract}
\maketitle

\section{The extra dimension}
When all the principal angles between two $r$-planes agree,
orthogonal projection from one to the other is a scalar times an isometry.
In a family with this property for every pair at the same angle,
how many dimensions are actually used? Two members already span
$2r$ dimensions when $0<\theta<\pi/2$. We ask when another member
can take the family outside this span.

Write $P_i$ for orthogonal projection onto $W_i$. The condition of
\emph{equi-isoclinicity} is
\begin{equation}\label{iso}
 P_iP_jP_i=sP_i\quad(i\ne j),\qquad s=\cos^2\theta\in(0,1).
\end{equation}
Equivalently, the cross-Gram of any two orthonormal frames for
distinct planes is $\sqrt s$ times a unitary matrix. We take inner
products linear in the second variable. Call a family
\emph{contained} if its span has dimension $2r$.

In the real case, Iverson and O \cite[Theorem 4.2]{IO} prove containment
in dimension $2r+1$ for even $r$ and projection length $\alpha\ne1/2$.
They ask about a similar result over $\C$ \cite[Remark 4.6]{IO}.
Their parameter is $\alpha=\sqrt s$. Both containment and the
resulting equivalence of existence in the two dimensions fail over
$\C$, already for even rank at $\alpha=1/\sqrt3$.

\begin{theorem}\label{main}
Let $r\ge2$ and $n\ge6$. Suppose $n$ complex $r$-planes in
$\C^{2r+1}$ satisfy \eqref{iso}. Then they are contained unless
\[
                         r=2,\qquad s=1/3,\qquad n\in\{6,7\}.
\]
At these parameters they exist and span $\C^5$.
Up to unitary maps and permutations there is one seven-member
family. Every four of its members span $\C^5$. Exactly two triples
fail to span, and they are disjoint. Each exceptional six is
obtained by deletion from such a family.
\end{theorem}

Put $c=2s-1$. For $n\ge6$, outside the exceptions in
Theorem~\ref{main}, the exact existence criterion is
\begin{equation}\label{criterion}
 c\ge-\frac1{n-1},\qquad 2^{\lfloor t/2\rfloor}\mid 2r,\qquad
 t=\begin{cases}n-1& c=-1/(n-1),\\ n& c>-1/(n-1).\end{cases}
\end{equation}
This is the familiar half-dimensional Clifford calculation,
recalled below. It rules out containment for $r=2$, $n\ge7$,
proving the absolute maximum seven.
Rank one must be excluded. In fact the cyclic shifts of
$(0,1,-\omega^j)/\sqrt2$ for $j=0,1,2$ and $\omega=e^{2\pi\ii/3}$
give nine equiangular lines spanning $\C^3$.

\begin{theorem}\label{table}
Let $n,r\ge2$ and $0<s<1$. In $\C^{2r+1}$ put
\[
 D=\sum_{i<j}(W_i+W_j)^\perp,\qquad b_0=\dim D.
\]
For \eqref{iso} the possibilities are exactly the following rows
subject to the dimension test below.
\[
\begin{array}{c|c|c}
 b_0&n&s\\ \hline
 1&\text{any}&\text{any}\\
 3&3,4,5&\text{any}\\
 5&4,5&1/4\le s<1/2\\
 5&6,7&1/3
\end{array}
\]
The remaining dimension $m=2r+1-b_0$ must be nonnegative.
If $m>0$, impose \eqref{criterion} with $m$ in place of $2r$.
The first row alone means containment.
\end{theorem}

Thus one can test both existence and containment with no genericity
condition. Writing $\nu_2$ for the exponent of two, the maximum
cardinality when the common nontrivial angle may vary is
\[
       \max\{2\nu_2(2r)+2,\ 5,\ 7\,\mathbf1_{\{r=2\}}\}.
\]
Indeed the first term is attained at the Gram equality in
\eqref{criterion}. For odd $r\ge3$ the second row permits five
with $s=3/8$ since $4\mid 2r-2$. For $n\ge6$ the last row leaves
no room for a nonzero complement.

The tight-frame conclusion of \cite[Theorem 4.2(b)]{IO} does
extend to $\C$. Indeed tightness requires $\sum P_i=nrI/(2r+1)$,
whereas a nonzero scalar complement has mean eigenvalue $n/2$
by Lemma~\ref{cliff}. Thus $D$ is the whole space, so $r=2$.
The required $s=(2n-5)/(5(n-1))$, obtained by compression,
fits the table only at $n=5$, $s=1/4$. Conversely at these
parameters $\tr((\sum P_i-2I)^2)=0$, giving tightness.

\begin{theorem}\label{forty}
There is a set of forty two-planes in $\C^5$ indexed by the points
of the symplectic polar space $W(3,3)$. At $s=1/3$, any family of
at least five two-planes satisfying \eqref{iso} lies in a unique
unitary image of this set and extends to seven if it has fewer
members. The same holds for four if $D=\C^5$. Such a four has
eight possible fifth planes. A five has four or five possible
sixth planes, and a six has two possible seventh planes.
\end{theorem}

Uniqueness here concerns the entire set, with the given planes fixed
in the ambient space. In particular the continuous problem of finding
another plane reduces to a finite incidence test. The completions
of a fixed four with $D=\C^5$ form a triangulated sphere
(Corollary~\ref{exchange}).

Section~\ref{construction} verifies the example directly and gives
a sharp obstruction to placing a subfamily in a hyperplane.
In Section~\ref{reduction} we split off the subspace generated by
the common perpendiculars. On its complement we have ordinary
Clifford relations. We solve the five-dimensional problem first,
then use the growth bound and Clifford divisibility to exclude
all further exceptions. Section~\ref{families} shows that the
threshold of six is sharp. In Section~\ref{weyl} we recover
symplectic coordinates from traces of triples of projections.
Section~\ref{quartic} identifies the classical $j$-planes of the
Burkhardt quartic \cite{BF} and proves uniqueness of its equation
from seven planes. Section~\ref{stability} proves local stability, including the
distinction between fixed and variable angles.

\subsection*{Methodology and AI use}
I directed this investigation and requested separate derivations
and adversarial checks. I used OpenAI Codex throughout, with
GPT-6.3 Astra selected for the manuscript work. AI systems found
the seven planes, formulated and derived the classification,
the finite completion and exchange results, the quartic reconstruction
and the stability theorem. They developed the proofs, searched for
prior work, prepared references, wrote and ran exact checks, critiqued
the arguments and drafted and revised the article. The proofs are
analytical. Auxiliary Python checks of coordinates, finite counts,
distances, spectra and derivative ranks are unnecessary for the proofs.
No independent human review or proof-assistant verification is claimed.

\section{The construction and a sharp obstruction}\label{construction}
Let $h,\chi$ be the standard orthonormal basis of $\C^2$. Write
$a=1/\sqrt3$, $b=\sqrt{2/3}$ and
\[
 p_j=ah+b\omega^j\chi\quad(j=0,1,2),\qquad
 J(x,y)=(-\bar y,\bar x).
\]
The lines of $h,p_0,p_1,p_2$ form a tetrahedron. Distinct squared
inner products are $1/3$. In a second copy take
$\mathcal W=\{h,\ii p_0,\ii p_1,\ii p_2\}$.
The inner products between distinct members of $\mathcal W$
are all $\pm\ii a$.

In $\C e\oplus(\C^2\otimes\C^2)$, with $e$ unit, take
\begin{equation}\label{example}
 \begin{aligned}
 A_j&=p_j\otimes\C^2\qquad (j=0,1,2),\\
 B_w&=\Span\{(e+\chi\otimes w)/\sqrt2,\ h\otimes Jw\}
                    \qquad (w\in\mathcal W).
 \end{aligned}
\end{equation}
The displayed frame of $B_w$ is orthonormal. Projecting onto $A_j$
gives orthogonal vectors with squared lengths $b^2/2=a^2$ and $a^2$.
Between two $B$ frames the cross-Gram is diagonal, with entries
$(1+z)/2$ and $\bar z$, where $z=\pm\ii a$. Both have modulus $a$.
The $A$ pairs are immediate. Two $A$'s span the tensor summand
and any $B$ supplies the fifth dimension.

\subsection*{Which triples span?}
Two $A$'s and one $B$ always span. Modulo one $A$, two $B$'s also
suffice since their $h\otimes Jw$ vectors span the two-dimensional tensor
quotient since $h$ is independent of the defining $p_j$. A first
frame vector then supplies the $e$ coordinate.
For three $B$'s, quotient by $h\otimes\C^2$, already spanned by the
second frame vectors. The first vectors span the quotient exactly
when the three $w$'s are affinely independent over $\C$.
Only the three $\ii p_j$ have a common affine line.
Thus the deficient triples are the three $A$'s and the three
$B_{\ii p_j}$. Every four span. Deleting one member of each deficient
triple gives five planes every three of which span.

\subsection*{One plane outside}
The usual spectral packing bound in dimension $2r$ for $k+1$
$r$-planes is $(k-1)/(2k)$ in squared projection length
\cite[Theorem 2.3]{BC}. We retain the same bound when only $k$ of the planes
are required to lie there.
\begin{proposition}\label{sharp}
Suppose $W_1,\ldots,W_k$ have dimension $r$ in a fixed $2r$-space
$V$, and $W_{k+1}$ meets $V$ nontrivially. Then
\[
              \max_{i\ne j}\|P_iP_j\|_{\rm op}^2\ge\frac{k-1}{2k}.
\]
\end{proposition}
\begin{proof}
Let $u$ denote the maximum and assume $u<1/2$.
On $V$ let $Z_i=2P_i-I$ for $i\le k$.
On each two-dimensional principal-angle block,
$\pa{Z_i}{Z_j}=(2\cos^2\theta-1)I$ for its angle $\theta$,
where $\{X,Y\}=XY+YX$. Indeed, in singular-vector bases the two
lines have inner product $\cos\theta$ and the formula follows by multiplication.
Thus the square of $\sum_{i\le k}Z_i$ is bounded above by
$[k+k(k-1)(2u-1)]I$. On a unit vector in $W_{k+1}\cap V$
the sum has expectation at most $-k(1-2u)$. Hence
$k(1-2u)^2+(k-1)(1-2u)\le1$, as desired.
\end{proof}

In dimension less than $3r$, an additional $r$-plane necessarily
meets $V$. Thus for $k\ge2$, $k$ planes at $s=(k-2)/(2(k-1))$ in $V$ admit
no such extension at the same angle. In particular, for $r\ge2$
in dimension $2r+1$ any four in a family of at least five at $s=1/3$
must span. Even if every compression in \eqref{iso} is within
$\epsilon$ in operator norm of $P_i/3$, containment of four requires
$\epsilon\ge3/8-1/3=1/24$. Sharpness for $r=2$ follows because five planes
in $\C^4$ at $s=3/8$ exist by the construction below.
One may even rotate one unit vector of the fifth plane towards a
new orthogonal direction through a small positive angle $\varphi$.
Its cross-Gram singular values against the others become
$\sqrt{3/8}$ and $\sqrt{3/8}\cos\varphi$, so the same tolerance
works while the five planes span $\C^5$.

\section{The common perpendiculars}\label{reduction}
Write $R_i=I-2P_i$ and let $E_{ij}$ project onto the line
$L_{ij}=(W_i+W_j)^\perp$. The principal-angle calculation gives
\begin{equation}\label{anti}
                  \pa{R_i}{R_j}=cI+(1-c)E_{ij}\quad(i\ne j).
\end{equation}
Thus the deviation from scalar anticommutators is a single line for
each pair. We first recall the scalar case.

\begin{lemma}\label{cliff}
On a nonzero complex space of dimension $m$, Hermitian involutions
$D_1,\ldots,D_n$ with $\pa{D_i}{D_j}=cI$ for $i\ne j$, $-1<c<1$,
exist exactly under \eqref{criterion} with $m$ in place of $2r$
for $n\ge2$. They have trace zero.
\end{lemma}
\begin{proof}
Squaring real linear combinations shows that the matrix with
diagonal $1$ and off-diagonal $c$ must be positive semidefinite.
This gives the inequality and its rank is $t$. Null combinations vanish
because they are Hermitian with square zero. An orthonormal basis for
the resulting real span, in this Gram metric, gives $t$ pairwise
anticommuting involutions $H_j$. Each has trace zero by conjugation
by another. The commuting involutions $\ii H_{2j-1}H_{2j}$ have
joint sign spaces of equal dimension since $H_{2j-1}$ flips just the $j$-th
sign. This gives divisibility.

Conversely use the Pauli matrices
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Y=\begin{pmatrix}0&-\ii\\\ii&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
In $\lfloor t/2\rfloor$ tensor factors take $X$ or $Y$ in position $j$,
preceded by $Z$'s and followed by identities. For odd $t$ add the
all-$Z$ tensor. Repeat by direct sum and form combinations using
$n$ real vectors with the required Gram matrix.
\end{proof}

The negative eigenspaces satisfy \eqref{iso}, by compressing the
anticommutator to either negative space. This proves the
half-dimensional criterion, including the regular simplex case of
Radon--Hurwitz Grassmannian codes. See \cite{LS} for the real
problem and \cite[Theorems 3.1 and 3.2]{RH} for the tight case.
It also supplies the five-plane example used above.

\begin{lemma}\label{growth}
For any subfamily of at least two planes, let $D$ be the span of
its lines $L_{ij}$. It reduces every reflection of the subfamily.
Its dimension starts at one for a pair and increases by zero or
two on adjoining a member. On $D$ each reflection has trace one.
\end{lemma}
\begin{proof}
In a triple the three lines either coincide or are independent.
Indeed coincident lines are fixed by all three reflections, and if
one line lies in the span of the other two it too is fixed by all three.
For independent lines expand
$\sum_{\rm cyc}[R_i,\{R_j,R_k\}]=0$ and use \eqref{anti}. Projecting
the output off the three lines gives
$\sum_{\rm cyc}P_{D^\perp}R_i E_{jk}=0$. Apply to vectors dual
to the three line generators. Each $R_i$ carries the opposite line
into $D$, and fixes the incident ones. This proves reduction for a
triple and hence for every subfamily by considering each line.

Restrict a pair to $D$. Off its common line the involutions have
scalar anticommutator and trace zero, since
$(R_j-cR_i)/\sqrt{1-c^2}$ there anticommutes with $R_i$ and squares
to $I$. Thus the positive space of $R_i$ in $D$ has dimension
$(\dim D+1)/2$. To see that the incident lines $L_{ij}$ span it,
project any nonincident line onto that positive space and use the
corresponding triple, where this assertion follows from the dimension
just computed. Adding a member adds at most one incident line for
a fixed old index $i$.
\end{proof}

In particular four indices give $\dim D\le5$, and on $D^\perp$
Lemma~\ref{cliff} applies. On $D$ the negative spaces have dimension
$(\dim D-1)/2$ and retain the same compressions. The case $\dim D=1$
is precisely containment.

\subsection*{Two fixed indices}
We record coordinates used in both remaining arguments.
Fix a pair $1,2$ with common line $\C e$. On its complement the pair
can be written $D_1\otimes I,D_2\otimes I$ on $\C^2\otimes\C^r$.
Indeed diagonalize $R_1$ and use the anticommuting involution in
Lemma~\ref{growth} to identify its two eigenspaces.
The traceless Hermitian $2$ by $2$ matrices are a real Euclidean
three-space with dot product $\tr(AB)/2$ and orthonormal basis
$X,Y,Z$. Their half-anticommutator is the dot product times $I$.
We call unit matrices in this space axes. In particular
$D_1\cdot D_2=c$. Put
\[
 D_0=(D_1+D_2)/(2\sqrt s),\qquad
 Y_0\perp D_1,D_2,\quad \|Y_0\|=1
\]
in this Euclidean metric. An axis at dot product $c$ with both is
\begin{equation}\label{sign}
 H_\sigma=(c/\sqrt s)D_0+\sigma gY_0,\quad
 g=\sqrt{1-c^2/s},\qquad \sigma=\pm1
\end{equation}
when $c^2\le s$. At $g=0$ use a single sign.
The squared overlap of two negative eigenlines is half of one plus
the dot product of their axes, by taking the trace of the product
of their line projections.

If $R_j$ does not fix $e$, the triple $1,2,j$ has line span
\begin{equation}\label{triple}
             \C e\oplus(\C^2\otimes\C w_j)
\end{equation}
for a unit $w_j\in\C^r$. Indeed the pair generates the full matrix
algebra on the first factor, so a reducing projection on the tensor
part acts on the second factor alone. On its complementary tensor
space $\C^2\otimes w_j^\perp$ the reflection $R_j$ has form
\begin{equation}\label{multi}
          (c/\sqrt s)D_0\otimes I+gY_0\otimes Z_j
\end{equation}
for a Hermitian involution $Z_j$. Expand in the identity and three
Pauli directions. The two anticommutators fix the identity
coefficient at zero and the two in-plane components as displayed,
and squaring gives the remaining coefficient square
$(1-c^2/s)I$. In particular $c^2\le s$ on a nonzero multiplicity
space and the coefficient vanishes at equality. The same expression
holds on all of $e^\perp$ for a third reflection fixing $e$.

\section{The five-dimensional calculation}\label{five}
Assume $r=2$, $n\ge4$. Choose the pair $1,2$ so that the number $m$
of reflections fixing $e$ is maximal. If all fix $e$, the complements
on $\C^4$ obey Lemma~\ref{cliff}, impossible for $n\ge7$.
We consider the noncontained case, so some index lies outside these $m$.

\subsection*{Two possible directions}
The $m$ reflections have only one common perpendicular line among
their pairs. Adding an outside index $j$ gives exactly the
three-space \eqref{triple}, by Lemma~\ref{growth}. Its orthogonal
complement supports $m+1$ axes of common dot product $c$. Three
require $c\ge-1/2$ and four require $c=-1/3$, by Gram rank in $\R^3$.
There cannot be five. Thus $m=2$ or $3$.

Write $h_\sigma$ for a negative unit eigenvector of $H_\sigma$.
By \eqref{triple} and \eqref{multi} each outside plane has an
orthonormal frame
\begin{equation}\label{frame}
 f_j=\sqrt{u_j}\,e+v_j\otimes w_j,\qquad
 g_j=h_{\sigma_j}\otimes Jw_j,\qquad \|v_j\|^2=1-u_j.
\end{equation}
Here $0<u_j<1$ since the reflection does not fix $e$ and the plane
cannot contain a vector orthogonal to the first plane.
Within a sign group no two $w_j$ lie on the same complex line,
since their $g_j$ would be proportional.

Suppress the subscript $j$ and set $y=v^*Y_0v$.
Compressing $R_i$ to $W_j$ gives $-cI$ for $i=1,2$, so
$v^*D_i v=-c-u$. Taking the three components of the traceless part
of $vv^*$ gives
\begin{align}
 y^2&=(1-u)^2-(c+u)^2/s,\label{quad}\\
 2|h_\tau^*v|^2&=1-u+c(c+u)/s-\tau g y \quad(\tau=\pm1).\label{eta}
\end{align}
Indeed the squared length of the Pauli expectation vector of $v$ is
$\|v\|^4$, and $h_\tau h_\tau^*=(I-H_\tau)/2$.

\begin{lemma}\label{large}
In a group of at least two outsiders of one sign, either each
$v_j$ is a multiple of the positive unit eigenvector $\chi_\sigma$
of $H_\sigma$, or the group has size two and $1/4<s<1/3$.
In the first case, called \emph{special}, after absorbing phases,
\[
        v_j=\sqrt{s/(1-s)}\,\chi_\sigma,\qquad
        |\ip{w_j}{w_l}|^2=s\quad(j\ne l).
\]
In particular any same-sign pair requires $s<1/2$.
\end{lemma}
\begin{proof}
Use coordinates $h_\sigma,\chi_\sigma$. The first two negative
lines have unit representatives $(\sqrt s,B e^{\pm\ii\phi})$,
where $B=\sqrt{1-s}$ and $2\sqrt s\cos\phi=T=\sqrt{4s-1}$.
Indeed the squared inner product fixes $\cos(2\phi)$ and we may
rotate the second coordinate. Write $v_j=(\eta_j,b_j)$ with
$b_j>0$ by phasing $w_j$. A zero second coordinate would force
$\|v_j\|=1$. Equal squared projections onto the two lines force
$\eta_j$ real and give
\[
          s\eta_j^2+B^2b_j^2+BT\eta_j b_j=s.
\]
Write $C=\ip{w_j}{w_l}$ and $d=\ip{Jw_j}{w_l}\ne0$. The cross-Gram is
\[
 \begin{pmatrix} F&-\bar d\eta_j\\ d\eta_l&\bar C\end{pmatrix},
 \qquad F=\sqrt{u_ju_l}+(\eta_j\eta_l+b_jb_l)C .
\]
Hence $\eta_j^2=\eta_l^2=E$, $|C|^2=(s-E)/(1-E)$ and
$F\eta_l=C\eta_j$. Here $C\ne0$ since otherwise $|F|=|C|=0$.
Equal nonzero $\eta$'s give equal $b$'s by the unique positive
root, whence $F=C$ forces $C=1$, impossible.

For opposite nonzero $\eta$'s we have $F=-C$,
$b_jb_l=s(1-E)/(1-s)$ and $(b_j-b_l)^2=T^2E/(1-s)$ by the quadratic.
Substitution of $u_i=1-E-b_i^2$ now yields
\[
 \frac{s-E}{1-E}
   =\frac{u_ju_l}{(1-E+b_jb_l)^2}
   =(1-2s)^2-\frac{(4s-1)(1-s)E}{1-E}.
\]
Thus $E=4s-1$, with $0<E<s$. This case cannot persist for
three indices. For $E=0$ the formulas give precisely the stated
special form.
\end{proof}

\subsection*{The range of angles}
For a pair of opposite signs put $L=|h_+^*h_-|^2=c^2/s$ and
$z=|\ip{w_j}{w_l}|^2$. Projecting each $g$ onto the other plane gives
\begin{equation}\label{cross}
 s=Lz+(1-z)\beta_j=Lz+(1-z)\beta_l,\qquad
 \beta_j=|h_{-\sigma_j}^*v_j|^2 .
\end{equation}
If $s\ne1/3$ then $m=2$ and $L\ne s$, so $z<1$. When both signs
occur all $\beta_j$ agree. Within a sign group of size at least two
both overlaps in \eqref{eta} are then fixed by the group and
\eqref{cross}. Adding the two equations fixes $u$ since $c/s\ne1$.
The opposite nonzero $\eta$ case of Lemma~\ref{large} would give
different $b_j$ and thus different $u_j$, so the group is special.
A special member has $\beta_j=s(1-L)/(1-s)=4s-1$, forcing $z=s$
in \eqref{cross}. Thus for $n\ge6$ with $s\ne1/3$, whether there
are one or two signs, four multiplicity lines have squared overlap
$s$. Their four axes in $\R^3$ force $s=1/3$, a contradiction.

For $n=5$ two of the three outsiders have the same sign if $m=2$.
Thus $s<1/2$. For $n=4$ and $D=\C^5$, every triple has line
span of dimension three by growth, and the two multiplicity lines
are distinct. Indeed if they agreed, both triple spaces in
\eqref{triple} would be the same reducing three-space, with four
negative lines there and hence all pair perpendiculars there.

Suppose $s\ge1/2$ in this last case. The two signs must be opposite.
By \eqref{cross}, $\beta_j=\beta_l\ge s$ since $L<s$.
By \eqref{quad}--\eqref{eta} this common value lies on the branches
\[
        \tfrac12\left(1-u+c(c+u)/s
           \ \pm g\sqrt{(1-u)^2-(c+u)^2/s}\right).
\]
The radical is strictly concave up to its positive zero. At zero
the plus branch has derivative $-1$, the minus branch $c/s\ge0$.
Thus the plus branch strictly decreases and the minus branch
strictly increases, even when $c=0$. Their ranges meet only at
the final endpoint, so both indices have the same $u$ and the same
branch, allowing either sign at that endpoint.

Order the signs $+,-$. Take $D_0=Z$, $Y_0=X$, with the anchor difference along $Y$.
Then $v_j,v_l$ have equal diagonal data, zero $Y$ component and
opposite $X$ components, so after phases they are $(x,y),(x,-y)$
with $x,y$ real and $x^2-y^2=(-c-u)/\sqrt s$. Write
$h_\pm=(B',\mp A')$ with $A',B'>0$,
$(A')^2+(B')^2=1$, $(A')^2-(B')^2=c/\sqrt s$.
For $\gamma=xB'+yA'$ we have $\gamma^2=\beta_j>0$. The cross-Gram
\[
       \begin{pmatrix}u+(x^2-y^2)C&-\bar d\gamma\\
                    d\gamma&-(c/\sqrt s)\bar C\end{pmatrix}
\]
has orthogonal rows, giving $u(1-C/\sqrt s)=0$. Thus $C=\sqrt s$. Equation~\eqref{cross}
now gives $\beta_j=4s-1\ge1$, impossible.

\subsection*{The exceptional angle}
Let $s=1/3$ and suppose $n\ge5$ or $n=4$ with $D=\C^5$.
In either case $D=\C^5$, since for five the scalar complement
violates \eqref{criterion}. We return to $a=1/\sqrt3$, $b=\sqrt{2/3}$.
For the special frames
\[
            (e+\chi_\sigma\otimes w_j)/\sqrt2,\qquad
                         h_\sigma\otimes Jw_j
\]
of one sign, the overlaps of distinct $w_j$ are $\pm\ii a$,
by the two diagonal entries of the cross-Gram. Thus the $w_j$
are real orthonormal in $\C^2$, so there are at most four.

If $m=3$, the third reflection fixing $e$ has form \eqref{multi} on
$e^\perp$. Each $w_j$ is an eigenvector of its multiplicity
involution since \eqref{triple} reduces all four reflections.
On $\C^2\otimes\C Jw_j$ the outside sign must be opposite to that
of the third reflection, as the four axes form a tetrahedron.
Thus all multiplicity lines are distinct. A nonscalar multiplicity
involution permits at most two, necessarily orthogonal if both
occur. There are at least two outsiders, and for orthogonal lines
the $g$--$g$ entry vanishes but the $f$--$f$ entry is
$\sqrt{u_j u_l}>0$, impossible. Thus the involution is scalar.
All outsiders have the same sign and are special by Lemma~\ref{large}.
The first three negative lines together with $h_\sigma$ form a
tetrahedron. By taking $h_\sigma=h$ they can be put in the form
$p_0,p_1,p_2$ of \eqref{example}. Choose first coordinates $a$,
so the second coordinates have modulus $b$ and mutual phase
cosines $-1/2$.

Suppose $m=2$. Again all outsiders are special. This follows
from Lemma~\ref{large} for a group of size at least two.
A singleton has an opposite member on a different multiplicity
line, by distinctness within signs or the four-member hypothesis.
Equation~\eqref{cross} with $L=s$ gives $\beta_j=s$.
Equations \eqref{quad}--\eqref{eta} imply
\[
          (2s-4/3+2u)^2=(2/3)(2/3-2u^2).
\]
The roots are $0,1/2$. Thus $u=1/2$ and $h_\sigma^*v=0$
by adding the two signs in \eqref{eta}.

If only one sign occurs we can add the missing tetrahedral negative
line tensored with $\C^2$ as a third plane perpendicular to $e$.
Indeed the two original lines and $h_\sigma$ have squared overlaps
$1/3$ and their axes extend to a tetrahedron by taking minus their
sum. The verification in \eqref{example} applies unchanged.

Suppose both signs occur. Choose coordinates
$\chi_\pm=(x,\pm y)$, $h_\pm=(y,\mp x)$, with $x,y>0$,
$x^2+y^2=1$ and $x^2-y^2=-a$. This is possible since the overlap
modulus is $a$. For opposite signs, in the notation of
Lemma~\ref{large}, the cross-Gram is
\[
       \begin{pmatrix}(1-aC)/2&-a\bar d\\ad&a\bar C\end{pmatrix}.
\]
If $d\ne0$, row orthogonality gives $C=a$. If $d=0$,
$w_l=Cw_j$ and the first entry forces $C=\pm\ii$.
In the latter case $u'=(\chi_+-C\chi_-)/\sqrt2$ has squared
overlap $1/3$ with both $h_+$ and $h_-$. Thus its line is one
of the original two negative lines, as on the sphere of axes the two
independent affine constraints admit at most two solutions.
Now $f_j-f_l=u'\otimes w_j$ and $g_j,g_l$ span
$\C^2\otimes\C Jw_j$. Together they supply the \emph{whole}
original plane $u'\otimes\C^2$ in the sum of these two outside planes.
This gives a deficient triple, contradicting $m=2$.

With no repeated line, every opposite overlap is $a$. Taking the
real inner product of the two group sums gives $kla\le\sqrt{kl}$
for group sizes $k,l$. Thus $kl\le3$. By interchanging the signs
if necessary there is a singleton. Put its multiplicity vector at
$h$ by a unitary. The other group consists of vectors $(a,bz_j)$
with $|z_j|=1$. Their mutual phase cosines are $-1/2$, so complete
them to three by using all three cube roots up to a common phase.
All new cross-Grams satisfy the same conditions. These three $w$'s
lie in a complex affine line. Their $f$'s span at most two
dimensions and so do their $g$'s. This gives a deficient triple
and we are back in the $m=3$ case.

In summary $n\le7$. Every family under consideration already has,
or can be enlarged to have, a triple of product planes and two to
four special planes of one sign. For two multiplicity vectors we
can add a third. In the real orthogonal complement of $w_1,w_2$
the projections of $\ii w_1,\ii w_2$ are orthogonal of length $b$,
since the original overlap is $\pm\ii a$. Prescribing real inner
products $\pm a$ independently against them gives a unit vector.
For three multiplicity vectors take either real unit normal.
For each old $w$, the real coordinates of $\ii w$ along the other
two old vectors have squares $1/3$, so the last coordinate also
has square $1/3$. This proves extension to seven.

\section{Uniqueness and extension}\label{unique}
For a seven-member family, form the complex Gram matrix $I+\ii a H$ of the four
multiplicity vectors. Here $H$ is real skew-symmetric with signs
off the diagonal and $HH^\top=3I$, since the imaginary inner product
is represented up to sign by multiplication by $\ii$ in a real
orthonormal basis. Some row has all three signs equal. Indeed after
permutation and possibly negation we may assume that the first row
off the diagonal is $+,+,-$ unless we are done. Column orthogonality
then gives $H_{23}=H_{24}=-H_{34}$, making row two or three constant
off the diagonal.

Send that distinguished vector to $h$ by a unitary on the second
factor. The remaining first coordinates are $\ii\epsilon a$ with
$\epsilon=\pm1$, and the second coordinates have mutual phase
cosines $-1/2$. A phase on the second coordinate thus gives
\[
                 \mathcal W_\epsilon=\{h,\ii\epsilon p_0,
                                     \ii\epsilon p_1,\ii\epsilon p_2\}.
\]
We show that the two signs give the same unordered configuration
by interchanging the deficient triples. Denote the tensor basis by
$e_{00},e_{01},e_{10},e_{11}$ in the order $h,\chi$ in each factor.
With $t=\ii\epsilon$, set
\[
 \begin{gathered}
 e'=(t e+\sqrt3\,e_{10})/2,\qquad M=(\sqrt3 e+t\,e_{10})/2,\\
 (e_{00}',e_{01}',e_{10}',e_{11}')=(e_{11},e_{01},-tM,-e_{00}).
 \end{gathered}
\]
These give an orthonormal basis. The first vectors of the cyclic
$B$ planes become
$bM+t a\omega^j e_{11}=t\omega^j(a\,e_{00}'+b\omega^{-j}e_{10}')$,
and the second vectors are proportional to
$a\,e_{01}'+b\omega^{-j}e_{11}'$. They give the new product triple.
The distinguished $B$ plane has basis proportional termwise to
$e'+t\,e_{10}',e_{01}'$. For the old product triple,
$a\,e_{00}+b\omega^j e_{10}$ is proportional to
$e'+a\,e_{10}'-b\omega^{-j}e_{11}'$, and
$a\,e_{01}+b\omega^j e_{11}$ gives the orthogonal multiplicity direction
in the new $h$ summand. Thus the four new multiplicity vectors are
$t h$ and $(a,-b\omega^{-j})$. Acting by $\operatorname{diag}(-t,t)$
on the second factor gives $\mathcal W_{-\epsilon}$.
This proves unitary uniqueness.

\begin{corollary}\label{six}
At $s=1/3$ in $\C^5$ there are two unlabelled unitary classes
of six planes and two of five, distinguished at each size by the
number of deficient triples. Four with $D=\C^5$ form one class.
Each fixed six admits exactly two seventh planes.
\end{corollary}
\begin{proof}
Each six is obtained by deletion, so has a deficient triple.
Use this triple as the three product planes. Each completion
must use the same special form in this gauge. The third anchor
forces the sign, and once $\chi_\sigma$ is fixed the normalized
$f$ with positive $e$ component determines $w$ uniquely.
Thus only the two opposite real normals work. Direct an edge
$j\to l$ when $\ip{w_j}{w_l}=\ii a$. Three vertices give
either a directed cycle or a transitive tournament. Each pattern
fixes the Gram up to permutation and hence the vectors up to
a unitary. Both triple counts occur by deleting the distinguished
member or a member of a deficient triple.

In the seven, the two deficient triples can each serve as the product
triple, by the basis change above. A five has either a full product
triple and two outsiders, or two members of each triple and the
distinguished plane. The former case is unique since the two $w$'s
have inner product $\ii a$ after ordering. In the latter case
independent rotations of the triples suffice. Indeed in the basis
$e,e_{00},e_{01},e_{10},e_{11}$ use
\[
      \operatorname{diag}(\omega^j,1,\omega^k,\omega^j,\omega^{j+k}).
\]
A four with $D=\C^5$ has no deficient triple by growth, hence
can always be taken as two product planes and two outsiders.
Again their Gram fixes the pair after ordering.
\end{proof}
\section{Excluding higher ranks}\label{higher}
We need one fact about complex lines. The borderline value here
comes from the scalar part of a family of six.
\begin{lemma}\label{lines}
There are no six lines in $\C^3$ with common squared overlap
$2/5\le s<1$.
\end{lemma}
\begin{proof}
For their line projections $Q_i$ put $T=\sum Q_i-2I$,
$u=5s-1\in[1,4)$. Then
$\tr T=0$, $t=\tr T^2=6u$ and $\tr(Q_iT)=u$.
On the six-dimensional symmetric square put
\[
 A=\sum_i Q_i\otimes Q_i,\qquad B=T\otimes T,\qquad
 L(H)=H\otimes I+I\otimes H.
\]
Let $\Pi$ be Hilbert--Schmidt projection off the identity and the
space of $L(H)$ for traceless Hermitian $H$. Traces on the symmetric
square are computed on the full tensor product after multiplying
by $(I+\mathrm{swap})/2$. In particular, for traceless Hermitian $H,G$,
\[
 \ip{L(H)}{L(G)}=5\tr(HG),\quad
 \ip{A}{L(H)}=2\tr(TH),\quad \ip{B}{L(H)}=\tr(T^2H).
\]
Thus $\Pi$ subtracts the scalar part and respectively
$2L(T)/5$ and $L(T^2-tI/3)/5$. Since $\tr A=6$ and $\tr B=t/2$,
\begin{align*}
 \|\Pi A\|^2&=6+30s^2-6-4t/5=30(s-2/5)^2,\\
 \|\Pi B\|^2&=3t^2/4-t^2/24-t^2/30=27t^2/40,\\
 \ip{\Pi A}{\Pi B}&=6u^2-3u-(2/5)\tr T^3.
\end{align*}
Here $\tr T^4=t^2/2$ by expanding with three eigenvalues summing
to zero. On the circle of such triples of squared norm $t$, the
sum of cubes is at most $6u^{3/2}$ since the multiplier equations give
at most two distinct roots, with maximum at
$(2,-1,-1)\sqrt u$ up to permutation. Cauchy--Schwarz would give
\[
 0\ge 6u^2-3u-\tfrac{12}{5}u^{3/2}-27u(s-2/5)
      =\tfrac35 u(\sqrt u-2)^2>0.\qedhere
\]
\end{proof}

\subsection*{Excluding a seven-dimensional span of pair perpendiculars}
Suppose $\dim D\ge7$. Fix one index and choose four independent
incident lines by Lemma~\ref{growth}. Together their five indices
have line span of dimension seven by that lemma. Restrict to this
space. Every four have line span five and every three have line
span three by growth. The two-dimensional scalar complement for
any four forces $c=-1/3$ by Lemma~\ref{cliff}.

Fix $1,2$ as in \eqref{triple}, now with $w_j\in\C^3$.
The three $w_j$ are pairwise independent. Otherwise the corresponding
four reflections would reduce the same three-space with four
negative lines, containing all their pair perpendiculars.
Consequently $1,2,j,l$ have line span
\[
        \C e\oplus(\C^2\otimes\Span\{w_j,w_l\}).
\]
The three $w$'s are independent. Otherwise all three choices give
the same five-space, reducing all five reflections with negative
rank two each, hence containing all their pair perpendiculars.

Restrict to any such five-space. Every triple still has three
independent pair perpendiculars, so no third reflection fixes
the common perpendicular of a pair. Thus the same pair $1,2$
is maximal with $m=2$ in every restriction. By
Section~\ref{five}, both outsiders are special. For fixed $j$ the first frame vector in \eqref{triple}
is fixed independently of $l$, since the negative space there is
a line. Thus its $v_j$ determines a single sign via
$\C v_j=\C\chi_{\sigma_j}$. The projection of $w_l$ onto $w_j^\perp$
spans an eigenline of $Z_j$ of \eqref{multi} with precisely that
sign, by reduction of the five-space. The two choices of $l$ give
independent vectors, forcing $Z_j=\sigma_j I$.
But on the orthogonal complement of each four-index span the
four axes form a tetrahedron, requiring the signs of $j,l$ to be
opposite for every pair. This is impossible.

\subsection*{Necessity in Theorem~\ref{table}}
If $\dim D=3$, its nonzero complement forces $s\ge2/5$ for
$n\ge6$ by \eqref{criterion}, contradicting Lemma~\ref{lines}
on $D$. For $\dim D=5$, restrict to $D$ and apply
Section~\ref{five}. The minimum number of indices for each
dimension follows from growth. This proves necessity and also
Theorem~\ref{main}, since \eqref{example} realizes the exceptions.

\section{Realizing the table}\label{families}
Direct sums with the scalar part in Lemma~\ref{cliff} preserve
each pair perpendicular, since a scalar pair has none. The row
$b_0=1$ uses a single common perpendicular. For $b_0=3$ we need
$n$ lines spanning $\C^3$. For three take a Gram matrix with
diagonal one and all off-diagonal entries $\sqrt s$. For $n=4,5$
the dimension test gives $s\ge(n-2)/(2(n-1))$. Take
\[
    (\sqrt{p_0},\sqrt{p_1}\zeta^j,\sqrt{p_2}\zeta^{2j}),
          \quad \zeta=e^{2\pi\ii/n},\quad 0\le j<n.
\]
Use the smaller solution of $p_1(1-p_1)=(1-s)/n$, and take
$p_0+p_2=1-p_1$ and $p_0p_2=(1-s)/8$ for $n=4$ or $(1-s)/5$
for $n=5$. Both roots are positive since $p_1<1/4$ and
$4p_0p_2\le1/2$. The nonzero shifts of the cyclic autocorrelation
of $(p_0,p_1,p_2,0,\ldots)$ all equal $(1-s)/n$, giving squared
overlaps $s$ by Fourier expansion. The three rows are independent.
A spanning triple gives three independent pair perpendiculars.

For $b_0=5$ with six or seven indices use \eqref{example} or
delete one member. The scalar complement vanishes by the angle.
It remains to realize the other five-dimensional row.

For each $1/4\le s<1/2$ we construct five planes in $\C^5$
satisfying \eqref{iso} with every triple spanning.
Take two product planes given by axes $D_1,D_2$ at dot product $c$
as in Section~\ref{reduction}. Choose one $H_\sigma$ from \eqref{sign},
with orthonormal positive and negative eigenvectors $\chi_\sigma,h_\sigma$.
Put $q=s/(1-s)$. The other three planes have frames
\[
       \sqrt{1-q}\,e+\sqrt q\,\chi_\sigma\otimes w_j,\quad
       h_\sigma\otimes Jw_j\qquad (1\le j\le3).
\]
Take the $w_j\in\C^2$ unit with all strictly upper Gram entries
equal to $C$, where
\[
    |C|^2=s,\qquad \Re C=(3s-1)/(2s).
\]
This is possible since $4s^3-(3s-1)^2=(1-s)^2(4s-1)$ and the
Gram matrix has positive order-two principal minors and determinant
$1-3s+2s\Re C=0$. Against a product plane the squared lengths
are $q(1-s)=s$ and $s$, with orthogonal projections of the frame
vectors. The other checks are $|1-q+qC|^2=|C|^2=s$.
The quotient argument of Section~\ref{construction} handles the
mixed triples. Finally the Gram determinant of
$w_2-w_1,w_3-w_1$ equals
$4(1-\Re C)^2-|1-\bar C|^2=(1-s)^3/s^2>0$.
Thus the three first frame vectors span three dimensions, orthogonal
to the two spanned by the second vectors.

Taking the two product planes and any two outsiders already gives
$\dim D=5$ by \eqref{triple}, since their multiplicity lines are
distinct. This finishes the proof of Theorem~\ref{table}.

\section{The forty planes}\label{weyl}
We now prove Theorem~\ref{forty}. We use the finite Weyl calculus
(see e.g.\ \cite{Gross}), with the following conventions.
Let $F=\mathbb F_3$ and give
$F^2\oplus F^2$ the symplectic form
$[(a,b),(c,d)]=a\cdot d-b\cdot c$. On the complex functions on
$F^2$ take the Weyl operators and parity
\[
 U_v f(x)=\omega^{b\cdot(x+a/2)} f(x+a),\quad v=(a,b),
 \qquad Rf(x)=f(-x).
\]
Thus $U_vU_w=\omega^{[v,w]/2}U_{v+w}$ and $RU_vR=U_{-v}$.
For $v\ne0$ the projection
$Q_v=(I+U_v+U_{-v})/3$ onto the fixed space commutes with parity
and has rank three, since $\tr U_v=0$. Also $\tr(RU_v)=1$
for every $v$ by the sole fixed coordinate. Thus $Q_v$ restricts
to a rank-two projection $P_v$ on the five-dimensional even space.
It depends only on the projective point $\{v,-v\}$.

If $[v,w]\ne0$, the two operators $U_{\pm w}$ take the range of
$Q_v$ to orthogonal eigenspaces of $U_v$ off the fixed space.
Thus $P_vP_wP_v=P_v/3$. Distinct points with $[v,w]=0$ give
commuting projections whose product has trace one on the even
space, by averaging the nine operators from their isotropic
two-space, with and without parity. Hence the forty planes are
distinct. The compatible subsets are the partial ovoids of $W(3,3)$,
sets of points no two orthogonal. Their finite enumeration is known.
In particular Lansdown \cite[Table 4.1]{Lans} records $2880$ of size
seven. We must show why arbitrary complex planes lead to this
finite geometry and why their ambient copy is determined.

For example the following seven labels are pairwise nonorthogonal,
in coordinate order $a_1a_2b_1b_2$.
\begin{equation}\label{labels}
       1000,\ 0010,\ 1010,\ 1120,\ 1021,\ 1121,\ 1221 .
\end{equation}
Unitary uniqueness and extension to seven already prove existence
of a copy in Theorem~\ref{forty}.

\subsection*{Recovering the alternating form}
For three compatible points $u,v,w$ put $x=[u,v]$, $y=[v,w]$,
$z=[w,u]$, and identify their nonzero values with signs.
Then
\begin{equation}\label{trace}
 \tr(P_uP_vP_w)=
 \begin{cases}
  1/6-\ii xyz/(6\sqrt3)&u,v,w\text{ independent},\\
  -2\ii xyz/(3\sqrt3)&u,v,w\text{ dependent}.
 \end{cases}
\end{equation}
Indeed the parity trace of $Q_uQ_vQ_w$ is
\[
 \frac1{27}\sum_{\lambda,\mu,\nu\in F}
 \omega^{(\lambda\mu x-\lambda\nu z+\mu\nu y)/2}
       =-\ii xyz/(3\sqrt3),
\]
since the $\lambda$ sum forces $\nu=\mu x/z$. The ordinary trace
is $1/3$ for independent labels. In the dependent case the relation
has coefficients $(y,z,x)$ and the trace becomes
$(1+2\omega^{xyz/2})/3=-\ii xyz/\sqrt3$.
Average the two traces to obtain \eqref{trace}.

In fact a triple is deficient precisely in the second case.
Choose orthonormal frames so that two cross-Grams are $aI$
and the third is $aU$. Diagonalizing $U$ splits the six-vector
Gram into two three-dimensional blocks. For an eigenvalue $z'$
the determinant is $1-3a^2+2a^3\Re z'=2a^3\Re z'$.
Both blocks are positive semidefinite of rank at least two, and
the sum of their determinants is twice the real part of the triple
trace. This proves the assertion.

\subsection*{Why the copy is unique}
Every family in Theorem~\ref{forty} has $D=\C^5$, hence includes
four with this property by choosing three independent incident
lines. A unitary fixing each of these four planes is scalar.
Indeed in the two-product, two-outsider form of
Corollary~\ref{six}, fix $e$ exactly after scaling. On the tensor
part the unitary is $I\otimes V$, since the first pair generates
the first matrix algebra. The $e$ components of the two special
frames force $V$ to fix both independent $w$'s. Equivalently the
projections have only scalar commutant, since any nontrivial
reducing space gives a nonscalar unitary.

The corresponding labels must span $F^4$. Otherwise a nonzero
symplectic perpendicular gives a nonscalar commuting $P_v$.
Now identify the same ordered planes in two copies of the model.
By \eqref{trace} all triple products of brackets agree. Change
signs of representatives to match the brackets with the first
point. Then every bracket agrees. Two spanning lists with the
same nonsingular ambient form and identical bracket matrices are
related by a symplectic map, since their relations are exactly
the kernels of those matrices.

Each symplectic map is implemented by a unitary. Indeed it permutes
the orthogonal matrix basis $U_v$ preserving multiplication and
adjoint. Such an automorphism is conjugation by a unitary, as seen
by transporting matrix units. It preserves $R$, since parity
implements negation and has trace one. On the even space this
unitary matches the two labelled lists. The given identification
can differ from it only by a scalar, proving uniqueness of the
forty-plane set. If four have $D\ne\C^5$, a circle of unitaries
fixes their planes by phasing $D$. It cannot preserve any whole
copy since a continuous permutation of a finite set is constant
and each copy contains a seven. Thus whenever such four lie in a
copy, there are infinitely many copies.

\subsection*{Counting actual extensions}
Any further plane must be in that same copy by applying uniqueness
to the larger family. In \eqref{labels} take the four indexed
$1,2,4,5$. They have no deficient triple by \eqref{trace}.
Indeed in the seven the dependent triples are precisely $123$ and
$567$. Thus after interchanging product triples if necessary they
are two product planes and two outsiders with independent
multiplicity lines. By \eqref{triple} their $D$ is all of $\C^5$.
A new point has the form $(1,p,q,t)$ where
$q=\pm1$ and
\[
           q+t-2\ne0,\qquad q-2-p\ne0 .
\]
There are eight choices. Adding index $3$ requires $q\ne1$, leaving
four. Adding index $6$ instead requires $q+t-2-p\ne0$, leaving five.
These represent the two classes of five by the triple count. Together with Corollary~\ref{six} this proves
Theorem~\ref{forty}.

\begin{corollary}\label{exchange}
Fix four two-planes in $\C^5$ satisfying \eqref{iso} at $s=1/3$
with $D=\C^5$. The eight possible fifth planes, with simultaneous
extensions as faces, form a triangulated sphere. Its twelve triangles
are the completions to seven. Keeping the four fixed, the minimum
number of single-plane replacements between added triples $T,T'$
is $3-|T\cap T'|$.
\end{corollary}
\begin{proof}
Compatibility is pairwise. By Theorem~\ref{forty} the degrees
are four or five and every edge belongs to two triangles.
Each vertex link is therefore a simple $2$-regular graph on four
or five vertices, hence a cycle. The graph is connected since every
component has at least five vertices. Thus we have a closed connected
surface. Its edge count lies between $16$ and $20$ and is divisible
by three by counting triangle sides. Hence there are $18$ edges,
$12$ triangles and four vertices of each degree. The Euler
characteristic is two, so the surface is a sphere.

One replacement crosses an edge. Two triangles sharing a vertex
are at distance at most two around its link. For disjoint triangles,
the three vertices opposite the edges of $T$ in its neighbors are
distinct. A repetition would give a vertex adjacent to all of $T$,
hence eight compatible planes, contrary to Theorem~\ref{main}.
Among the five vertices outside $T$, these three must meet $T'$.
One step thus reduces to the shared-vertex case. Each replacement
can introduce at most one target plane, proving optimality.
\end{proof}

\subsection*{How strongly do four span?}
For any four in a family of at least five at these parameters,
the sum $S$ of their projections satisfies the sharp inequality
\[
                        S\ \ge\ \frac{3-\sqrt5}{2}I.
\]
Indeed there are just two cases. A deficient triple allows us
to use the three product planes and $B_h$, after a multiplicity
unitary. Without such a triple, take two product planes and
$B_h,B_{\ii p_0}$. In that order the characteristic polynomials are
\begin{align*}
 &(x-2)^2(x-1)(x^2-3x+1),\\
 &x^5-8x^4+24x^3-\tfrac{100}3 x^2+\tfrac{191}9 x-\tfrac{44}9 .
\end{align*}
For a direct way to check the expansion take $T=\sum p_jp_j^*$
over the first three or first two product indices and let $G$
concatenate the displayed $B$ frames in \eqref{example}. Multiply
$x\det(xI-T)^2$ by
$\det(I-G^*\operatorname{diag}(1/x,(xI-T)^{-1}\otimes I)G)$.
In the second case substitution of $1/2-x$ gives strictly negative
coefficients, so the smallest root exceeds $1/2$. The first case
attains the bound.

\subsection*{Symmetry}
The projective unitary group of the forty is $\operatorname{PSp}_4(3)$.
Indeed the preceding recovery argument makes every symmetry
symplectic, and the kernel on projective points is $\{\pm I\}$.
For the seven the projective unitary group is $C_3\times C_3$.
The two deficient triples must be preserved as a pair. The traces
in their cyclic orders in \eqref{example} are $-2\ii/(3\sqrt3)$ and
$2\ii/(3\sqrt3)$, by substitution. Moreover
$\tr(P_{A_j}P_{B_h}P_{B_{\ii p_k}})=1/6-\ii/(6\sqrt3)$
for all $j,k$, by the independent rotations and the case $j=k=0$.
Thus a unitary cannot interchange the triples, since this would
conjugate the last trace. Only rotations remain, and the pointwise
stabilizer is scalar. Complex conjugation and the basis change of
Section~\ref{unique} give an antiunitary interchange.

\section{A quartic determined by seven planes}\label{quartic}
There is a classical geometry behind the forty. In this section
we projectivize the \emph{orthogonal complements}, which have
complex dimension three before projectivization.

\begin{proposition}
In the even model the forty complements give the forty classical
$j$-planes of the Burkhardt quartic. The seven complements of any
exceptional seven determine this quartic uniquely up to scale.
\end{proposition}
\begin{proof}
Choose representatives $r_i$ of the four directions in $F^2$,
put $y_0=f(0)$ and $y_i=2f(r_i)$, $1\le i\le4$. The Hermitian
weights in these coordinates are $1,1/2,1/2,1/2,1/2$.
The Burkhardt equation \cite[eq.~(1)]{BF} is
\[
         y_0(y_0^3+y_1^3+y_2^3+y_3^3+y_4^3)+3y_1y_2y_3y_4=0 .
\]
For $v=(0,b)$ the kernel is $y_0=y_i=0$ for $r_i\perp b$.
For $v=(r_i,0)$ it is $y_0+y_i=0$, $\sum_{j\ne i,\ j>0}y_j=0$,
by summing along cosets. Both lie on the quartic, the second by
the sum of three cubes. Multiplication by $\omega^{q(x)}$ for
a homogeneous quadratic $q$ over $F$ preserves the quartic since
$\sum_i q(r_i)=0$, checked on the three monomials. Conjugating
a translation this way gives all $v=(r_i,b)$ since the polar form
of $q$ evaluated against $r_i$ can be any linear functional.
Every plane on a quartic threefold lies on its Hessian, because
at each point the Hessian form vanishes on the underlying
three-space and so is singular. The intersection here is the union
of forty $j$-planes \cite[pp.~2, 9]{BF}. Thus our forty distinct
planes exhaust them.

To see how seven determine the equation, return to the tensor
model. In coordinates $(E,X,U,T,Z)$ on $e,e_{00},e_{01},e_{10},e_{11}$, put
\[
 x=X,\quad y=U/\sqrt2,\quad z=Z,\quad
 A=-\sqrt2 T,\quad B=-(T+\ii\sqrt3 E)/\sqrt2 .
\]
The two deficient triples give respectively
\[
    x=uA,\ y=-uz \quad(u^3=1),\qquad
    z=vB,\ y=vx \quad(v^3=1).
\]
The remaining complement is $y=0,\ B=-\omega A$.

Here is a short coefficient elimination for the first six.
Associate to each monomial $A^iB^jx^ky^lz^m$ of degree four the
two keys
\[
       (j,l+m,k+l\bmod 3),\qquad (i,k+l,m+l\bmod 3).
\]
By substitution, for each first key the coefficients sum to zero
with signs $(-1)^l$, and for each second key they sum to zero
without signs. Delete simultaneously all monomials alone at
either key and repeat. For clarity the successive counts are
$70,37,19,13,12$. The survivors in cyclic order are
\[
 \begin{array}{l}
 yz^3,\ y^4,\ x^3y,\ A^2xz,\ A^2By,\ ABxz,\ AB^2y,\ B^2xz,\\
 x^2z^2,\ Axyz,\ ABy^2,\ Bxyz .
 \end{array}
\]
Consecutive terms in each row, including the last and first,
alternate sharing the first and second keys. Thus one coefficient
per row suffices. Two independent solutions, checked by substitution,
are
\[
 y(z^3+y^3-x^3)-(A^2-AB+B^2)xz+AB(A-B)y,\qquad
 (xz+Ay)(xz-By).
\]
Only multiples of the first vanish on the last complement, since $1+\omega+\omega^2=0$
and the second restricts to $x^2z^2$.
\end{proof}

\section{Stability and the angle parameter}\label{stability}
The extension counts concern exact equalities. We finish by showing
that small two-sided errors lead to proportionally small displacement
from the exact solutions. Allowing the angle to move makes a
difference for some subfamilies.

Let $\mathcal M_n$ be the product of $n$ Grassmannians of two-planes
in $\C^5$ and the interval $(0,1)$, using projection matrices and
$s$ as coordinates with the product Euclidean metric (Frobenius norm
on matrices). Write $\mathcal Z_n$ for the solutions of \eqref{iso}
and let
\[
     \delta(P,s)=\max_{i\ne j}\|P_iP_jP_i-sP_i\|_{\rm op}.
\]
\begin{samepage}
\begin{theorem}\label{stable}
Near any solution at $s=1/3$ with $D=\C^5$ and $4\le n\le7$,
$\mathcal Z_n$ is a smooth manifold and
\[
              \operatorname{dist}((P,s),\mathcal Z_n)\le C\delta(P,s)
\]
for some local constant $C$. If a triple is deficient, the local
solutions form just the simultaneous unitary orbit with $s=1/3$.
Otherwise they form that orbit varying smoothly with $s$ as in
Section~\ref{families}, using four or five members respectively.
On the fixed-angle slice the same estimate holds with distance
to the fixed orbit in all cases.
\end{theorem}
\end{samepage}

\begin{proof}
Order the given solution with two product planes first and at least
two special outsiders of the same sign. Include a third product
plane exactly when a triple is deficient. This is possible by
Corollary~\ref{six} and the description of the seven.
Without a deficient triple the models from Section~\ref{families}
give a smooth family through the point up to a fixed unitary and
permutation. Indeed one can choose the upper Gram entry smoothly
near $1/3$, realize the Gram by first realizing the positive definite
leading two-by-two block and then solving for the remaining vector, and choose the axes smoothly. The explicit triple
test there ensures the correct class. Choose this ordering in that
case and use the same first-pair gauge for the model and the path
below.

Take any smooth path in $\mathcal M_n$ through this solution with
error $O(t^2)$ in a real parameter $t$. We work modulo $O(t^2)$
through the tangent calculation. A smooth unitary change of
coordinates puts the first pair in the product gauge for $s(t)$
to this accuracy. To see this, use the polar decomposition of the
cross-Gram, whose positive part is $\sqrt{s(t)}I+O(t^2)$. The
component of the second frame off the first has positive part
$\sqrt{1-s(t)}I+O(t^2)$ as well. The remaining unit vector is $e$.

For each outsider, the frame description \eqref{frame} still holds
to first order. Here are details to justify using a reduction
obtained for exact solutions. Each pair perpendicular varies smoothly
since the two planes remain disjoint. The same polar argument on
that pair gives \eqref{anti} to first order. In the triple with
the two anchors, the three line generators remain independent, with
bounded duals. The commutator argument of Lemma~\ref{growth} then
shows that the triple projection commutes with the three reflections
modulo $O(t^2)$. This projection has rank three and fixes $e$,
so its restriction to $e^\perp$ has rank two. Commutation with
the anchor pair gives the restriction the form $I_2\otimes T+O(t^2)$
by taking matrix blocks. Thus $T$ is Hermitian with $T(0)$ a
rank-one projection and $T^2=T+O(t^2)$. Its spectral projection
near one has rank one and differs from $T$ by $O(t^2)$, giving
a smooth choice of $w_j$.
On the complementary two-space the Pauli expansion \eqref{multi}
fixes the axis to the original sign at $s(t)$ since $g\ne0$.
On the triple space the negative line persists to the same accuracy,
by the same spectral projection argument on the compressed projection.
Normalize its first coordinate positively. This proves the claimed
first-order frame description.

Apply the real coordinates of Lemma~\ref{large} to the outsiders.
The phase choice there is smooth since $b_j>0$ and $\sin\phi\ne0$.
The imaginary part of $\eta_j$ vanishes to first order by the two
anchor equations. In $F\eta_l=C\eta_j$ the initial values are
$C=\pm\ii a$, $F=(1+C)/2$ and $\eta_j=\eta_l=0$. Since $F/C$
is nonreal initially, both real derivatives of $\eta$ vanish.
The quadratic gives $b_j^2=s/(1-s)+O(t^2)$,
$u_j=1-b_j^2+O(t^2)$. Thus every outsider stays special to first order. The diagonal
cross-Grams fix $|C|^2=s$ and $\Re C=(3s-1)/(2s)$ to this order
for each pair. Each imaginary sign is fixed by continuity. Subtract the derivative of the model at the same $s(t)$ when the
angle is free. The resulting Gram derivative determines the vectors up to an
infinitesimal unitary, since two are a complex basis. Indeed a
zero Gram derivative on that basis gives a skew-Hermitian map,
and the pairings with the basis force the same motion for all
remaining vectors. The corresponding unitary on the second factor
also carries the $Jw_j$ lines correctly by orthogonality.
This proves the tangent assertion when there
is no third product plane.

For a third product plane write the corresponding reflection, in
the splitting at $e$, as
\[
             R_*=\begin{pmatrix}1&t u^*\\t u&H\end{pmatrix}+O(t^2).
\]
The first entry follows by squaring. For its pairs with the two
anchors the common lines start at $e$, so the tensor blocks of
their line projections are $O(t^2)$. Consequently $H$ obeys the
scalar anticommutators with the anchors to first order. In
\eqref{multi} the multiplicity involution starts at a scalar sign
and hence has zero derivative by squaring. Thus
$H=H_{-\sigma}(s(t))\otimes I+O(t^2)$, where $\sigma$ is the sign
of the outsiders. Squaring $R_*$ also puts $u$ in the initial
negative space $p\otimes\C^2$ of $H$.

The off-diagonal compression of $R_*$ in each special frame forces
$\ip{h_\sigma\otimes Jw_j}{u}=0$ at the starting point. Indeed
the tensor block contributes zero since $w_j\perp Jw_j$.
As $p$ is nonorthogonal to $h_\sigma$ and two $w_j$ are independent,
$u=0$. The $g_j$ diagonal compression now forces the four axes of
the anchors and $H_\sigma$ to have all off-diagonal dot products
$c(t)$ to first order. Their sum starts at zero, so its squared
norm $4+12c(t)+O(t^2)$ has zero derivative. Thus $s'(0)=0$.
The Gram argument leaves only the simultaneous unitary motion.

To conclude, use the smooth orbit, or its smooth family parametrized
by $s$, as a local submanifold of solutions. It is embedded locally
by the scalar stabilizer and, in the second case, the $s$ coordinate.
We have proved that the derivative of the list of residual matrices
has precisely its tangent space as kernel, since every tangent
vector in the ambient manifold is represented by a smooth path.
In local coordinates straightening the submanifold, the derivative
in the transverse variables is bounded below at the point. Continuity
and Taylor expansion in those variables give the claimed linear
bound, using equivalence of norms. In particular there are no other
nearby zeros. Restricting the argument to constant $s$ proves the
last assertion. The orbit has real dimension $25-1=24$,
and a free angle adds one.
\end{proof}

The estimate is for the deviation of the full compressions from a
scalar. An upper bound on their norms alone does not impose these
linearized equations.

\end{document}